\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,top=1.02in,bottom=1.06in,headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{accent}{HTML}{155E67}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={The optimal competitive ratio for online knapsack with four retrievals},pdfauthor={Joshua Wicoff},pdfsubject={A sharp bound for the proportional problem with removal and total recourse four}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}

\newcommand{\refitem}[1]{\par\hangindent=1.8em\hangafter=1\makebox[1.8em][l]{[#1]}\ignorespaces}
\begin{document}\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink}The optimal competitive ratio for online\\[3pt]knapsack with four retrievals\par}
\vspace{3pt}{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small\lead{Abstract}We prove that the optimal strict competitive ratio for deterministic proportional online knapsack with free removal and four single-item retrievals over the entire input is \(6/5\). Item sizes are unrestricted up to capacity, and the algorithm receives no end signal. This proves tightness of the lower bound of B\"ockenhauer et al.\ at four uses of recourse. In the reduced problem, if free choices first fall short while the offline optimum is below five sixths of capacity, one retrieval secures an optimal pair. In one branch a second retrieval secures the two smallest items before five items can fit.\par\endgroup

\sect{1}{The result}
Items of sizes in \((0,1]\) arrive one by one. A pack of capacity one earns its total size. Keeping a packed item, removing it, and accepting the current arrival are free. Returning a previously seen item absent from the pack costs one retrieval, whether it was rejected or later removed. The budget covers the whole input. There is no indication of the last arrival and no final repacking step.

B\"ockenhauer et al.\ [1, Theorem 1] prove a lower bound of \(1+1/(k+1)\) for \(k\) total retrievals. They match it through \(k=3\) and give an upper bound of \(5/4\) at \(k=4\). They ask about tightness for \(k\ge4\) [1, Table 1 and \S5]. Fotakis et al.\ [2] study guarantees depending on bounds on item sizes.

\lead{Theorem}With at most four retrievals in total the optimal deterministic strict competitive ratio is \(6/5\). In particular a single online policy maintains at least \(5/6\) of the offline optimum after every arrival, with no additive term.

This settles the case \(k=4\). We give the upper bound and include the matching specialization of [1] for completeness.

\sect{2}{Scaling and free choices}
Multiply sizes and capacity by six. A load of at least 5 suffices forever. Upon achieving it, freeze the pack and reject all later arrivals. Give each item its arrival index. Rank items by size and then index, and break any remaining ties by lexicographic order of increasing index lists. All subset tests use only the prefix already seen, including the arrival. To implement a target set, discard everything outside it and add the missing items. Only old items absent from the previous pack cost retrievals. Perform all tests before changing the pack.

\lead{Reduction}As in [1, Lemma 1], it suffices to handle items of sizes strictly between 1 and 5. Take any item of size at least 5 on arrival and freeze. Until then run the restricted policy on its own subsequence and also keep all items of size at most 1. If the planned load exceeds 6, omit these latter items one at a time in index order until it fits. The last omission costs at most 1, so the result exceeds 5. Plan the omissions before making any retrieval and freeze. Until an overflow occurs, the total size \(T\) of the small items adds \(T\) to the restricted load and at most \(T\) to the restricted optimum. This proves the reduction without extra retrievals.

Henceforth every item has size in \((1,5)\). At most five fit. We use the following observation repeatedly. When a feasible subset meeting fixed cardinality and load conditions first exists, every witness contains the current arrival. Otherwise it was available before this arrival.

\lead{Initial rule}Let \(S\) be the old pack, \(H\) its load, \(x\) the arrival, \(P\) the new offline optimum and \(G\) the greatest feasible load obtainable from \(S\cup\{x\}\) for free. We denote an item and its size by the same letter.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item If \(P\ge5\), take an optimum and freeze. This first crossing uses \(x\) and costs at most four retrievals.
\item If \(P<5\) and \(G\ge5P/6\), take a maximizing free set and repeat.
\item Otherwise take an optimum. We prove next that this costs just one retrieval and leaves a pair with a specific load guarantee.
\end{enumerate}

During the free phase the load never decreases, since keeping the old pack is allowed. Every missing old item \(y\) satisfies
\[
 y\le H,\qquad y+H>6. \tag{1}
\]
At its first exclusion it was available alone and could not fit in addition to the maximizing free pack chosen then. Both inequalities persist by monotonicity.

\sect{3}{The first paid pair}
Suppose \(G<5P/6\) and \(P<5\). Then \(H\le G<25/6\). The previous guarantee bounds the old optimum by \(6H/5<P\). Thus any optimum uses \(x\), and it also uses a missing old item \(y\), since otherwise it would be free.

\lead{The arrival does not fit with the old pack}Suppose instead that \(H+x\le6\). Then \(G=H+x\), so \(H<19/6\) and \(y>17/6\) by (1). At the step excluding \(y\), no item \(z\) retained then could have fit with \(y\), since that free pair would have had load greater than \(23/6>H\). Thus every item retained then exceeded \(6-y\ge6-H>17/6\).

The pack at that step was a singleton of size at least \(y\), and remained such a singleton until the arrival of \(x\). Adding an item would have exceeded \(H\), and a free replacement could only leave the new arrival. Consequently every old item exceeds \(17/6\), using (1) for the missing ones. An optimum of load below 5 containing \(x,y\) can only be this pair, but \(H+x\ge y+x\). This contradicts the failure of the free test.

\lead{The optimum has two items}Now \(H+x>6\), so \(x,y>6-H>11/6\). Any third member \(w\) of an optimum has \(w<4/3\), and must be retained by (1). Also \(x<5-11/6-1=13/6\). Replacing \(w\) by \(x\) gives a free load satisfying
\[
 6-4/3 < H+x-w < 25/6+13/6-1 < 6.
\]
This exceeds \(G\), a contradiction. Hence the optimum is exactly \(x,y\).

Since \(5>P=x+y>12-2H\), we have \(H>7/2\) and \(P>6H/5>21/5\). Take the pair for one retrieval. Write its members as \(p\le q\) and its fixed load as \(B=p+q\). Since \(B>21/5>25/6\), this pack suffices while the optimum stays below 5. Three retrievals remain.

\sect{4}{Using the pair}
\lead{Case 1. The smaller item satisfies \(p\le12/5\)}Hold the pair until a feasible set of load at least 5 first appears. If any such witness has at most four items or meets the pair, take it and freeze. Every witness contains the arrival, so this costs at most three retrievals.

Otherwise choose a disjoint five-item witness \(a\le b\le c\le d\le e\). Averaging gives \(a+b\le12/5\) and \(a+b+c\le18/5\). If \(B+a\le6\), add \(a\) and freeze since \(B+a>5\). Otherwise \(a>6-B\).
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item If \(p>2\), take \(p,a,b,c\). The sum exceeds 5 and is at most \(12/5+18/5=6\).
\item If \(p\le2\), take \(q,a,b\). The sum exceeds \(B-p+2(6-B)=12-B-p>5\). Since \(p>11/6\) and \(B<5\), it is less than \(19/6+12/5<6\).
\end{itemize}
Each choice uses at most three items from outside the pair. Freeze.

\lead{Case 2. The smaller item satisfies \(p>12/5\)}We have \(p<5/2\) and \(q<13/5\). No item of size at most \(3/2\) has appeared by the time we acquire the pair. Indeed \(x\) is in the pair, and any such old \(z\) had to be in \(S\) by (1). Replacing \(z\) by \(x\) would give
\[
 9/2<H+x-z<25/6+13/5-1<6,
\]
contradicting \(G<25/6\).

Keep the pair until the second arrival of size at most \(3/2\), giving priority throughout, including on that arrival, to the following stopping rule. If a feasible load of at least 5 appears, take a witness and freeze. No five items fit through this step, since at least three of any five would exceed \(3/2\) and the other two exceed 1. Thus the first witness costs at most three retrievals.

If the second such item arrives without a stopping witness, keep \(p\) and the two items of size at most \(3/2\). Retrieve the earlier one, for a total cost of two. The load is less than \(5/2+3<6\). We now hold \(p\) and the two smallest items seen.

\sect{5}{Finishing with two retrievals}
Keep \(p\) with the two smallest items, replacing a displaced minimum by the arrival for free. The load cannot increase on replacement and always exceeds \(12/5+2=22/5\). Before each replacement test in order for the following feasible sets.
\[
\begin{array}{cll}
\toprule
\text{Test}&\text{Number of items}&\text{Required load}\\
\midrule
1&\text{at most three}&\text{at least }5\\
2&\text{four}&\text{at least }26/5\\
3&\text{five}&\text{any}\\
\bottomrule
\end{array}
\]
All tests failed at the transition. While they fail, the optimum is below \(26/5\), so the required load is below \(13/3<22/5\). At the first success use the first applicable rule below and freeze.

\lead{At most three}Take the witness. It contains the arrival and costs at most two retrievals.

\lead{Four}Let \(c,d\) be the two largest witness members, so \(c+d\ge13/5\). Let \(u,v\) be the two smallest items in the prefix including the arrival. They are available free from the previous minima and the arrival. Both \(c,d\) have at least two predecessors in the witness under the fixed order, so they are distinct from \(u,v\). Replacing the two smaller witness items by \(u,v\) gives \(u+v+c+d\le6\).

If \(p\) is one of \(c,d\), take \(u,v,c,d\). The sum exceeds \(2+12/5+1>5\). Otherwise \(p+c+d>12/5+13/5=5\). Take these three if feasible. If they overflow, take \(u,v,c,d\) since their sum exceeds \(2+6-p>5\). Only \(c,d\) can cost retrievals.

\lead{Five}The witness contains the arrival. Use the two minima held \emph{before} this arrival, the arrival itself and the two largest of the four old witness members. These last two are distinct from the old minima by the same rank argument. Replacing the smaller old members by the old minima cannot increase the sum. All five therefore fit, and their load exceeds 5. This costs at most two retrievals even when the arrival becomes a new minimum.

The total cost is bounded by four directly, by \(1+3\), or by \(1+1+2\). Every decision is made on the current prefix. This proves the upper bound.

\sect{6}{Sharpness}
We specialize [1, Theorem 1 and Table 3] to four retrievals and capacity six. Fix \(0<\epsilon<1/6\). Present four copies of \(A=1+\epsilon\) and then \(B'=5+6\epsilon\). If \(B'\) is absent stop, since \(B'/(4+4\epsilon)>6/B'\). Otherwise \(B'\) stands alone.

Present a fifth \(A\). If the pack contains neither \(B'\) nor all five copies, the same stopping bound holds. If \(B'\) remains, end with \(1-5\epsilon\). The optimum fills 6 with the five copies and this item. It cannot fit with \(B'\), and at most four copies can be retrieved. Thus the algorithm gains at most \(B'\).

Taking all five copies instead has exhausted the four retrievals. Present \(C=5+\epsilon\). If it is discarded, end with \(1-\epsilon\). The optimum pairs this with \(C\). The five copies alone weigh \(5+5\epsilon\), and at most four fit with the complement, giving gain at most \(B'\).

If \(C\) is taken it stands alone. Present 1. Dropping \(C\) leaves gain at most 1 and loses on stopping. Keeping \(C\) forces rejection of 1, so finish with 5. The optimum packs 1 and 5 while the algorithm gains at most \(C\). Every branch gives some prefix with ratio at least \(6/B'\). Letting \(\epsilon\) tend to zero proves the lower bound \(6/5\). \fin

\par\addvspace{8pt}
\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical arguments, internal checks and manuscript. The proofs have not been independently verified by a human.
\par\addvspace{4pt}\lead{References}

\raggedright \refitem{1}H.-J. B\"ockenhauer, R. Klasing, T. M\"omke, P. Rossmanith, M. Stocker and D. Wehner. \href{https://doi.org/10.1016/j.jcss.2025.103697}{Online knapsack with removal and recourse}. \emph{Journal of Computer and System Sciences} 155 (2026), 103697.
\refitem{2}D. Fotakis, L. Gourv\`es, A. Pagourtzis and P. Patsilinakos. \href{https://arxiv.org/abs/2610.40290v2}{Leveraging Recourse and Size Bounds for Online Knapsack with Removable Items}. arXiv:2610.40290v2, 2026.
\par\endgroup
\end{document}